\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{array,booktabs,tabularx,longtable}
\usepackage[pdfusetitle,colorlinks=true,allcolors=blue,pagebackref=true]{hyperref}
\renewcommand*{\backrefalt}[4]{%
  \ifcase#1\relax
  \or{\small Cited on page~#2.}%
  \else{\small Cited on pages~#2.}%
  \fi}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\DeclareMathOperator{\ord}{ord}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\allowdisplaybreaks
\title{An alternative proof of the extended Riemann hypothesis via Frobenius correlations}
\author{Baiying Liu}
\date{}
\makeatletter
\let\PaperTitle\@title
\let\PaperAuthor\@author
\def\ps@paper{%
  \def\@oddhead{\hfil\normalfont\small\scshape
    \ifodd\value{page}The extended Riemann hypothesis via Frobenius correlations\else\PaperAuthor\fi\hfil}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\normalfont\thepage\hfil}%
  \let\@evenfoot\@oddfoot}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
We give an alternative proof of the extended Riemann hypothesis
for Dedekind zeta functions and finite-order Hecke $L$-functions.
Using OpenAI's spectral height inequalities, we bound a Frobenius
correlation on two intervals of fixed width, uniformly in their
separation. Summing over the Galois group gives convergence of the
individual Laplace transforms. A character sum over a subgroup
then recovers the logarithmic derivative of the Hecke $L$-function.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{altintro}

Let $F$ be a number field and let $\psi$ be a finite-order Hecke
character of $F$, that is, a continuous character of finite order
of its id\`ele class group. Write $L_F(s,\psi)$ for its
primitive Hecke $L$-function. In particular $L_F(s,1)=\zeta_F(s)$.

\begin{theorem}[Extended Riemann hypothesis]\label{target}
For every such $F$ and $\psi$,
\[
 L_F(\rho,\psi)=0,\qquad 0<\Re\rho<1
 \qquad\Longrightarrow\qquad \Re\rho=\tfrac12 .
\]
The conclusion holds also after omission of finitely many Euler factors.
\end{theorem}

Taking $F=\Q$ gives the Riemann hypothesis and its generalization
to Dirichlet $L$-functions. The principal character is included.
We assume neither the Riemann hypothesis nor Artin holomorphy.

\paragraph{Relation to the Artin paper.}
This paper gives a separate account of the interval inequality and
the Laplace transform argument of \cite[\S\S2, 4 and 7]{LiuArtin}.
We include the arithmetic proof and give a direct calculation for
an arbitrary finite-order Hecke character in Section~\ref{direct}.
The two-interval argument for Dedekind zeta functions already
appears in \cite[Lemma~7.1]{LiuArtin}. The covolume proof in
\cite[Theorem~1.1]{LiuERH} uses a different estimate for prime sums.

OpenAI \cite[Theorem~1.1 and Corollary~1.2]{OAI} treats Dedekind
zeta functions and the zeros and poles of Artin $L$-functions. Our
arithmetic inputs are the volume comparison and the estimates
for integer parts in \cite[Theorem~8.4 and Lemma~9.6]{AS}.
We also use the local calculations and changes of basis in
\cite[Lemmas~6.18 and 9.10]{AS}. We state the specializations
needed here and prove the interval inequality from them.

\paragraph{Two intervals.}
Fix a finite Galois extension $L/\Q$ with group $G$ and a width
$0<\beta\le1/10$. The two intervals have endpoints and heights
\[
 [0,\beta),\quad [x,x+\beta),\qquad 1,\quad e^{x/2}
 \qquad(x>\beta).
\]
For a prime power $p^j$ the translation between them is $j\log p$.
The first interval is attached to the identity of $G$ and the
second to an element $c\in G$. The correlation counts those
Frobenius powers equal to $c$. The choice of heights makes the
upper bound for the difference from the main term independent
of $x$, since $1+e^x e^{-x}=2$.

The translation by Frobenius and the main term come from the work
of Alp\"oge and his collaborator described by Nelson
\cite[ART~2, \S\S2.3--2.4]{Nelson}. Problems~2.4.1--2.4.3 of ART~2 treat two intervals and
include an estimate under the extended Riemann hypothesis. Here the estimate is
obtained before locating the zeros.

\paragraph{Why the sum over the group comes first.}
An upper bound for each centered sum $q_c$ gives nonnegative
functions $C-q_c$. The Laplace transform of their sum involves
only $-\zeta_\Q'/\zeta_\Q$. On the positive real axis the pole
from $s=1$ cancels and the alternating series excludes real
zeros in $(0,1)$. Positivity gives convergence for the sum and
hence for each term. We may now select the identity element to
recover $\zeta_L$ or take a character sum to recover $L_F(s,\psi)$.
This order of the argument avoids any assumption about real zeros
of the latter functions.

For related one-sided estimates and uses of positivity see Axiom
Math \cite[Proposition~5.5 and Theorem~5.7]{Axiom} and
Chen \cite[Proposition~2.1]{Chen}. Chen treats nontrivial
irreducible Artin representations using a frequency parameter
and a bound for a triangularly weighted prime sum.

Section~\ref{prelim} states the interval inequality.
Sections~\ref{laplacepart} and~\ref{direct} deduce
Theorem~\ref{target}. Sections~\ref{altarith}--\ref{descent}
give the arithmetic proof, including the terms at ramified primes.

\paragraph{Acknowledgments.}
The author's work on Frobenius correlations was motivated by
Alp\"oge's announcement \cite[item~7]{AAC} and by OpenAI's work
on spectral height inequalities. OpenAI Codex assisted with
drafting and checking the argument.

\section{The interval inequality}\label{prelim}
We fix the notation used in Sections~\ref{laplacepart}
and~\ref{altarith}. Frobenius is arithmetic throughout.
At a prime above $p$ it induces the $p$-power map on the residue
field for an extension of $\Q$.

Throughout the paper $\mathbb N=\{0,1,2,\ldots\}$.
Let $L/\Q$ be finite Galois, $G=\operatorname{Gal}(L/\Q)$,
$m=|G|$. For unramified $p$, let $\mathcal C_p$ denote its
arithmetic Frobenius conjugacy class. The action of $G$ on
primes above $p$ is transitive and the Frobenius map respects
conjugation. Thus the proportion of these primes with Frobenius
$c$ is $s_p(c)=\mathbf1_{\mathcal C_p}(c)/|\mathcal C_p|$.
Set $s_p=0$ at ramified primes and take $K\ge1$ at least as
large as every ramified prime. For bounded measurable nonnegative $f_\tau$
supported in $[0,T]$ put
\begin{align*}
 P(f)&=\sum_{p>K,\ j\ge1}\log p
 \sum_{c,\tau\in G}s_p(c)
 \int_{\R}f_\tau(u-j\log p)f_{c^j\tau}(u)e^{-u}\,du,\\
 I_a(f)&=\sum_\tau\int_{\R}f_\tau(u)e^{-au}\,du,\qquad
 M(f)=I_1(f)I_0(f)/m .
\end{align*}
Only $p^j\le e^T$ can contribute. Increasing $K$ can only
decrease $P(f)$.

\begin{theorem}[Interval inequality]\label{rectcomp}
For a finite list of group elements $\tau_i\in G$, starts $t_i\ge0$,
widths $b_i>0$ and heights $n_i\ge0$, suppose the half-open
intervals with the same $\tau_i$ are pairwise disjoint. Put
\[
 f_\tau=\sum_{\tau_i=\tau}n_i\mathbf1_{[t_i,t_i+b_i)},\qquad
 D_L=m^{-1}\log|\operatorname{disc} L|.
\]
Then, with $\gamma_{\rm E}$ Euler's constant,
\begin{equation}\label{rectineq}
\begin{aligned}
 P(f)-M(f)&\le\sum_i n_i^2 e^{-t_i} C_L(b_i),\\
 C_L(b)&=\frac{1-e^{-b}}2
 \left(D_L-\gamma_{\rm E}-\log(2\pi)
       -\log(1-e^{-b})+\frac{b}{e^b-1}\right).
\end{aligned}
\end{equation}
\end{theorem}
\paragraph{Prescribed intervals.}
In \cite[ART~2, Theorem~2.3.1]{Nelson} the step functions are
chosen for each height. Here the intervals, widths and heights
are prescribed in advance. Sections~\ref{altarith} and~\ref{intervals}
apply \cite[Theorem~8.4]{AS} to one
scalar order for each interval and each lift of $\tau_i$.
For fixed $\tau$, disjointness gives
\[
 \max_{i:\,\tau_i=\tau} n_i\mathbf1_{[t_i,t_i+b_i)}
 =\sum_{i:\,\tau_i=\tau} n_i\mathbf1_{[t_i,t_i+b_i)}=f_\tau
\]
with empty maximum zero. The finite places contribute $P(f)$
and cancel the relative discriminant in \eqref{descendcontacts}.
Combining the archimedean term with the remaining discriminant
gives $C_L(b_i)$.

\section{A fixed width and the critical line}\label{laplacepart}
We use Section~\ref{prelim} and the interval inequality
proved in Sections~\ref{altarith}--\ref{descent}. The Laplace transform of a
nonnegative function will turn a one-sided bound into
absolute convergence. This deduction from Theorem~\ref{rectcomp}
requires no explicit formula.

Fix $0<\beta\le1/10$ and a bound $K$ covering the ramified
primes. Write $1_G$ for the identity of $G$. For $x>\beta$ and
$c\in G$ let
\[
 f^{c,x}_\tau(u)=
 \mathbf1_{\tau=1_G}\mathbf1_{[0,\beta)}(u)
 +\mathbf1_{\tau=c}e^{x/2}\mathbf1_{[x,x+\beta)}(u),\qquad
 E_c(x)=P(f^{c,x})-M(f^{c,x}).
\]
The heights make the diagonal independent of the separation,
$\sum_i n_i^2 e^{-t_i}=1+e^x e^{-x}=2$.

Put $b(u)=e^{-u/2}\mathbf1_{[0,\beta)}(u)$ and define
\[
 H(v)=\int_{\R}b(t)b(t+v)\,dt,\qquad
 a_{p,j}(c)=\sum_{d^j=c}s_p(d),\qquad B=\beta(1-e^{-\beta}).
\]
In particular
\[
 H(v)=e^{-|v|/2}\bigl(1-e^{-(\beta-|v|)_+}\bigr),
 \qquad x_+=\max(x,0).
\]
Since $j\log p>\beta$, only the translation from the first
interval to the second contributes. Substitution gives
\[
 \begin{aligned}
 P(f^{c,x})&=\sum_{p>K,\,j\ge1}
    \frac{\log p}{p^{j/2}}a_{p,j}(c)H(x-j\log p),\\
 M(f^{c,x})&=\frac Bm\bigl(e^{x/2}+2+e^{-x/2}\bigr).
 \end{aligned}
\]
Thus $E_c$ depends only on the conjugacy class of $c$.
For all $x\ge0$ put
\[
 q_c(x)=\sum_{p>K,\,j\ge1}
 \frac{\log p}{p^{j/2}}a_{p,j}(c)H(x-j\log p)-\frac Bm e^{x/2}.
\]
The sum is locally finite and vanishes on $[0,\beta]$
since $2\beta<\log2$. Thus $q_c$ is continuous and bounded
on compact intervals, with
$E_c(x)=q_c(x)-B(2+e^{-x/2})/m$ for $x>\beta$.

\begin{lemma}\label{onewaylap}
Suppose $E_c(x)\le C e^{\alpha x}$ for every $c$ and $x>\beta$,
where $0\le\alpha<1/2$. Then
\[
 \int_0^\infty |q_c(x)|e^{-\sigma x}\,dx<\infty
 \quad(\sigma>\alpha),\qquad
 \zeta_L(s)\ne0\quad(1/2+\alpha<\Re s<1).
\]
\end{lemma}
\begin{proof}
For $C'=\max(C,0)+3B/m$,
\[
 q_c(x)\le
 \begin{cases}
 0 & (0\le x\le\beta),\\
 Ce^{\alpha x}+3B/m &(x>\beta),
 \end{cases}
 \qquad R_c(x):=C'e^{\alpha x}-q_c(x)\ge0 .
\]

Write $\mathcal L q(z)=\int_0^\infty q(x)e^{-zx}\,dx$.
The correlation formula for $H$ gives its bilateral transform
\[
 W(z)=\int_\R H(v)e^{-zv}\,dv
 =\prod_{\pm}\frac{1-e^{-(1/2\pm z)\beta}}{1/2\pm z}.
\]
Use removable values at $z=\pm1/2$. Then $W(1/2)=B$.
For $|\Re z|<1/2$ both exponentials have modulus less
than one, so $W(z)\ne0$.
For $\sigma=\Re z>1/2$, the support of $H(x-j\log p)$ lies
in $x>0$. Its integral against $e^{-\sigma x}$ equals
$p^{-j\sigma}W(\sigma)$. The prime terms therefore have
absolute integral at most
\[
 W(\sigma)\sum_{p,j\ge1}(\log p)p^{-j(\sigma+1/2)}<\infty .
\]
Consequently
\[
 \mathcal L q_c(z)=W(z)\sum_{p>K,\,j\ge1}
   a_{p,j}(c)(\log p)p^{-j(z+1/2)}
       -\frac{B}{m(z-1/2)}.
\]
We use the meromorphic continuation and functional equation of
Dedekind zeta functions \cite[Ch.~VII, (5.11)]{N},
\cite[Theorem~5.22]{Poonen}. Put $D_F(s)=-\zeta_F'(s)/\zeta_F(s)$ and let $D_{F,K}(s)$
be its Euler terms above rational primes $p\le K$, holomorphic
for $\Re s>0$. With $s=z+1/2$ we obtain
\[
 \begin{aligned}
 \mathcal L\Bigl(\sum_c q_c\Bigr)(z)
   &= W(z)\bigl(D_\Q(s)-D_{\Q,K}(s)\bigr)-\frac{B}{z-1/2},\\
 m\mathcal L q_{1_G}(z)
   &= W(z)\bigl(D_L(s)-D_{L,K}(s)\bigr)-\frac{B}{z-1/2}.
 \end{aligned}
\]
Indeed, for $p>K$ of residue degree $f$ in $L$,
\[
 \sum_c a_{p,j}(c)=1,\qquad
 m a_{p,j}(1_G)=m\mathbf1_{f\mid j},
\]
and the $m/f$ primes of norm $p^f$ together contribute
$(m/f)\log(p^f)=m\log p$ precisely when $f\mid j$.

\emph{Positivity and the abscissa of convergence.}
For the nonnegative function $R=\sum_c R_c$ the first identity
gives
\[
 \mathcal L R(z)=\frac{mC'}{z-\alpha}
 -W(z)\big(D_\Q(1/2+z)-D_{\Q,K}(1/2+z)\big)
 +\frac{B}{z-1/2}.
\]
The right side is holomorphic near every real $z>\alpha$.
At $z=1/2$ its residue is $-W(1/2)+B=0$. For $0<s<1$
the alternating series $(1-2^{1-s})\zeta_\Q(s)$ is positive.

Suppose the abscissa of convergence $\sigma$ of $\mathcal L R$
exceeds $\alpha$. Take $h>0$ so small that the continuation
is holomorphic in $|z-\sigma|<4h$. Its Taylor series about
$\sigma+h$ then converges at $\sigma-h$. We may differentiate
under the integral at $\sigma+h$ since
$x^ke^{-hx/2}$ is bounded and the integral converges at
$\sigma+h/2$. Every term at $\sigma-h$ is nonnegative, so
monotone convergence gives
\[
 \sum_{k\ge0}\frac{(2h)^k}{k!}
  \int_0^\infty x^k e^{-(\sigma+h)x}R(x)\,dx
 =\int_0^\infty e^{-(\sigma-h)x}R(x)\,dx<\infty,
\]
contrary to the definition of $\sigma$. Hence
\[
 |q_c(x)|\le C'e^{\alpha x}+R_c(x)\le C'e^{\alpha x}+R(x),
\]
so for $u>\alpha$,
\[
 \int_0^\infty |q_c(x)|e^{-u x}\,dx\le
 \frac{C'}{u-\alpha}+\mathcal L R(u)<\infty.
\]
Each $\mathcal L q_c$ is holomorphic on $\Re z>\alpha$.
The identity for $m\mathcal L q_{1_G}$ extends there by
uniqueness of meromorphic continuation. A zero $\rho$ of
$\zeta_L$ with $1/2+\alpha<\Re\rho<1$ would give a pole on
the right of residue $-W(\rho-1/2)\ord_\rho\zeta_L\ne0$,
a contradiction.
\end{proof}

By Theorem~\ref{rectcomp}, $E_c(x)\le 2C_L(\beta)$.
Lemma~\ref{onewaylap} with $\alpha=0$ excludes zeros in
$1/2<\Re s<1$. Reflection gives the critical line for $\zeta_L$.
Taking $L=\Q$ already gives the classical Riemann hypothesis.
For any number field $F$, let $L$ be its Galois closure over $\Q$.
By Aramata--Brauer \cite[p.~325]{Brauer73}, $\zeta_L/\zeta_F$ is
entire. Thus every zero of $\zeta_F$ in the open strip is a zero
of $\zeta_L$. This proves Theorem~\ref{target} for $\psi=1$.

For the remaining characters it suffices to use the abelian
factorization at the end of Section~\ref{direct}. We first show
how the same transforms recover each individual $L$-function.

\section{Finite-order Hecke characters}\label{direct}

In Section~\ref{laplacepart} we used two linear combinations of
the prime sums, the sum over $G$ and the term at $1_G$.
The following calculation includes both as special cases.

\subsection{A character sum over a subgroup}

Let $E/F$ be the finite abelian extension attached to $\ker\psi$
by global class field theory \cite[Ch.~VI]{N},
\cite[Lecture~28, Theorems~28.4, 28.6 and 28.7]{Suth}.
Take $L/\Q$ finite Galois containing $E$, and put
\[
 G=\operatorname{Gal}(L/\Q),\qquad
 H=\operatorname{Gal}(L/F),\qquad
 A=\operatorname{Gal}(E/F).
\]
For $\mathfrak p\mid p$ put $N\mathfrak p=p^{f_{\mathfrak p}}$.
If $\psi_{\mathfrak p}$ is trivial on the local units,
put $\psi(\mathfrak p)=\psi_{\mathfrak p}(\pi_{\mathfrak p})$
for any uniformizer $\pi_{\mathfrak p}$. Otherwise put
$\psi(\mathfrak p)=0$. Thus for $\Re s>1$,
\[
 L_F(s,\psi)=\prod_{\mathfrak p}
 (1-\psi(\mathfrak p)(N\mathfrak p)^{-s})^{-1}.
\]
Take $K$ at least as large as every rational prime ramified in $L$.
Inflate the character of $A$ to $\chi$ on $H$. With arithmetic
reciprocity, for $p>K$ and $\mathfrak P$ above $\mathfrak p$ in $L$,
\[
 \chi(\mathrm{Frob}_{\mathfrak P/\mathfrak p})=\psi(\mathfrak p).
\]
The image in $A$ is independent of the choice of $\mathfrak P$.

\begin{lemma}\label{projection}
For $p>K$ and $j\ge1$,
\[
 \frac{m}{|H|}\sum_{h\in H}\chi(h)a_{p,j}(h)
 =\sum_{\substack{\mathfrak p\mid p\\ f_{\mathfrak p}\mid j}}
 f_{\mathfrak p}\,\psi(\mathfrak p)^{j/f_{\mathfrak p}} .
\]
\end{lemma}
\begin{proof}
For each prime $\mathfrak P$ of $L$ over $p$ write
$d_{\mathfrak P}=\mathrm{Frob}_{\mathfrak P/p}$.
These elements all have the same order $f$, so there are $m/f$
such primes. By the definition of $a_{p,j}$,
\[
 \frac m{|H|}\sum_{h\in H}\chi(h)a_{p,j}(h)
 =\frac f{|H|}
 \sum_{\substack{\mathfrak P\mid p\\d_{\mathfrak P}^{\,j}\in H}}
        \chi(d_{\mathfrak P}^{\,j}).
\]
Group the terms by the prime $\mathfrak p$ of $F$ below
$\mathfrak P$. The decomposition groups in $G$ and $H$ are
$\langle d_{\mathfrak P}\rangle$ and
$\langle d_{\mathfrak P}^{\,f_{\mathfrak p}}\rangle$,
respectively \cite[Ch.~I, (9.4), (9.6) and p.~58]{N}.
Indeed Frobenius over $\mathfrak p$ raises residue classes to
the power $p^{f_{\mathfrak p}}$. Thus
\[
 \#\{\mathfrak P:\mathfrak P\mid\mathfrak p\}=\frac{|H|f_{\mathfrak p}}f,
 \qquad d_{\mathfrak P}^{\,j}\in H\ \Longleftrightarrow\
 f_{\mathfrak p}\mid j .
\]
When $f_{\mathfrak p}\mid j$ we have
\[
 \chi(d_{\mathfrak P}^{\,j})
 =\chi(\mathrm{Frob}_{\mathfrak P/\mathfrak p})^{j/f_{\mathfrak p}}
 =\psi(\mathfrak p)^{j/f_{\mathfrak p}} .
\]
Multiplication by $f/|H|$ gives the stated coefficient.
\end{proof}

\begin{proof}[Direct proof of Theorem~\ref{target}]
Write $D_\psi(s)=-L_F'(s,\psi)/L_F(s,\psi)$ and let $D_{\psi,K}$ denote
the Euler terms above $p\le K$. For $\Re s>1$,
\[
 (D_\psi-D_{\psi,K})(s)=
 \sum_{p>K}\sum_{\mathfrak p\mid p}\sum_{a\ge1}
 \psi(\mathfrak p)^a f_{\mathfrak p}(\log p)p^{-a f_{\mathfrak p}s}.
\]
The sum of the omitted local logarithmic derivatives is
holomorphic on $\Re s>0$. With $s=1/2+z$, Lemma~\ref{projection}
gives initially for $\Re z>1/2$
\begin{equation}\label{weighted}
 \frac{m}{|H|}\sum_{h\in H}\chi(h)\mathcal Lq_h(z)
 =W(z)(D_\psi-D_{\psi,K})(s)
  -\mathbf1_{\chi=1}\frac{B}{z-1/2}.
\end{equation}
The coefficient of the last term is $|H|^{-1}\sum_h\chi(h)$.
For $\chi=1$, taking $H=G$ or $H=\{1_G\}$ recovers the two
identities in Lemma~\ref{onewaylap}.

The left side of \eqref{weighted} is holomorphic on $\Re z>0$
by the absolute convergence in Lemma~\ref{onewaylap} with
$\alpha=0$. Hecke's theorem gives meromorphic continuation
and the functional equation relating $\psi$ and $\bar\psi$
\cite[Ch.~VII, (8.5)--(8.6)]{N},
\cite[Definition~5.20 and Theorem~5.22]{Poonen}.
A zero $\rho$ with $1/2<\Re\rho<1$ would therefore give the
right side a pole at $z=\rho-1/2$ of residue
\[
 -W(\rho-1/2)\ord_\rho L_F(s,\psi)\ne0 .
\]
At a real place the finite-order character is trivial or the
sign, and at a complex place it is trivial. The corresponding
gamma factors have neither zeros nor poles in the open strip.
Applying the same argument to $\bar\psi$ and reflecting excludes
zeros in the other half of the strip.

Finally, omitting an unramified Euler factor multiplies $L_F$
by $1-\psi(\mathfrak p)(N\mathfrak p)^{-s}$, which does not
vanish for $\Re s>0$. This proves the imprimitive assertion.
\end{proof}

\subsection{The abelian factorization}

For comparison, once the Dedekind assertion of
Section~\ref{laplacepart} is known, the usual abelian
factorization suffices \cite[Corollary~1.2]{OAI},
\cite[Ch.~VII, (10.5)--(10.6)]{N}. We include the local calculation.

At a prime $\mathfrak p$ of $F$ let $I\subset A$ be inertia
and let $g\in A/I$ be arithmetic Frobenius of order $f$.
Put $T=(N\mathfrak p)^{-s}$. Local reciprocity identifies the
image of the units with $I$, and a uniformizer maps to $g$
modulo $I$ \cite[Lecture~27, Theorem~27.2 and pp.~6--7,
and Lecture~28, pp.~2--3]{Suth}. Only characters trivial on $I$ contribute a nontrivial Euler factor.
The restriction $\widehat{A/I}\to\widehat{\langle g\rangle}$
is surjective with kernel of order $|A|/(|I|f)$. Indeed the kernel
is the dual of $(A/I)/\langle g\rangle$, so the image has order $f$.
Thus every $f$-th root of unity occurs equally often as $\eta(g)$.
Consequently
\[
 \prod_{\substack{\eta\in\widehat A\\\eta|_I=1}}
 (1-\eta(g)T)^{-1}=(1-T^f)^{-|A|/(|I|f)}
 =\prod_{\mathfrak P\mid\mathfrak p}
   (1-(N\mathfrak P)^{-s})^{-1}.
\]
Here $\mathfrak P$ runs over primes of $E$. Multiplication for
$\Re s>1$ and continuation give
\[
 \zeta_E(s)=\prod_{\eta\in\widehat A}L_F(s,\eta).
\]
All factors are holomorphic in the open strip. A zero of
$L_F(s,\psi)$ there is therefore a zero of $\zeta_E$.

\section{The scalar volume comparison}\label{altarith}

To prove Theorem~\ref{rectcomp} we apply the volume inequality
\cite[Theorem~8.4]{AS} over a totally imaginary extension $E$
of $L$. Each interval
gives one scalar order for each lift of its group element.
We take their maximum and return to $L$ by counting the
contacts between lifts.

We first state the finite and archimedean forms in the
normalization of \cite[\S8.1]{AS}, and derive the scalar
inequality~\eqref{asscalar}. Section~\ref{intervals} constructs
the orders to which we apply it. Section~\ref{descent} evaluates
the resulting terms.

\subsection{The local quadratic forms}
We use the variables $u>0$ and $x=1/u$ below. The variable in
the correlation of Section~\ref{prelim} is $\log u$.

For a totally imaginary finite Galois field $E/\Q$, put
$e=[E:\Q]$, $D_E=e^{-1}\log|\operatorname{disc} E|$.
Write $(g,u)\in\operatorname{Gal}(E/\Q)\times(0,\infty)$.
For compactly supported step functions on these pairs let
\[
 B(q)=\sum_g\int q(g,u)\frac{du}{u},\qquad
 R(q)=\sum_g\int q(g,u)\frac{du}{u^2},\qquad
 C_E(q)=\sum_{v\mid p,\ p<\infty}\frac{[E_v:\Q_p]}e C_v(q).
\]
We recall the finite and archimedean quadratic forms of
\cite[(5.2), (6.3), (6.17) and p.~145]{AS}.
At $v\mid p$ fix an embedding $E\hookrightarrow\overline{\Q}_p$
inducing $v$ and normalize the valuation by $\nu_v(p)=\log p$.
Write $u=p^a y$ with $1\le y<p$ and $a\in\mathbb Z$.
For fixed $y$ index the pairs by $\xi=(g,a)$ and put
\[
 q_\xi=q(g,p^ay),\quad
 c(\xi)=(g^{-1}v,\mathrm{Fr}^{-a}\bar g),\qquad
 C_v(q)=\int_1^p\sum_{\{\xi,\xi'\}}q_\xi q_{\xi'}c_{\xi,\xi'}
                      \frac{dy}{y^2}.
\]
Here $\bar g$ is the induced embedding of the residue field
at $g^{-1}v$ into $\overline{\mathbb F}_p$ and $\mathrm{Fr}$
is the $p$-power map. The sum runs over unordered pairs of distinct indices.
We call $c_{\xi,\xi'}$ the local contact between them. For $\xi'=(g',a')$, with $e_v$ the ramification index,
\[
 c_{\xi,\xi'}=\begin{cases}
 0,& c(\xi)\ne c(\xi'),\\
 p^{-a}\nu_v(g\pi_w-g'\pi_w),& c(\xi)=c(\xi'),\ a=a',\\
 p^{-\max(a,a')}(\log p)/e_v,&c(\xi)=c(\xi'),\ a\ne a',
 \end{cases}
\]
where in the second case $\pi_w$ is a uniformizer at
$w=g^{-1}v=(g')^{-1}v$. At an unramified prime two distinct
embeddings have no equal-frequency contact. If the support
lies in $u_0\le u\le u_1$, $0<u_0<u_1$, a contact with
$a\ne a'$ requires $p\le p^{|a-a'|}\le u_1/u_0$.
Thus only finitely many primes contribute.

At infinity write the pieces of $q$ in the reciprocal variable
$x=1/u$ as intervals $J_i$ of lengths $m_i$ with automorphisms $g_i$
and values $q_i^*$. At each embedding with complex conjugation
$c$, the contribution to $2A_\Gamma$ from an interval $[z,y]$
of length $m_i=y-z$ is
\[
 (q_i^*)^2\big[-(\gamma_{\rm E}+\log(2\pi))m_i+
             y\log y-z\log z-m_i\log m_i\big].
\]
For each unordered pair $i<j$ add
\[
 -q_i^*q_j^*\int_{J_i}\!\int_{J_j}
 \left(\frac{\mathbf1_{g_i=g_j}}{|x-x'|}
       +\frac{\mathbf1_{g_i=cg_j}}{x+x'}\right)\,dx'\,dx .
\]
Average over the $e$ embeddings to get $2A_\Gamma(q)$.
Intervals for a fixed $g$ have disjoint interiors. For adjacent
intervals of lengths $a,b>0$ the singularity is integrable,
and
\[
 \int_0^a\!\int_0^b\frac{ds\,dt}{s+t}
 =(a+b)\log(a+b)-a\log a-b\log b .
\]
Thus subdivision of an interval of constancy leaves the form
unchanged. Put
\[
 W_E(q)=A_\Gamma(q)+\tfrac12D_E R(q^2)+B(q)R(q)/e-C_E(q).
\]
We use no sign assumption on $W_E$.

\subsection{Integral orders and changes of basis}
We describe the part of \cite[Definitions~8.1 and~8.3]{AS} used
in Sections~\ref{intervals} and~\ref{descent}. Each initial line
carries a nonnegative integral order at each pair $(g,u)$.
In the terminology of \cite{AS}, a packet is one such line
together with a decomposition of its order into indicators.

Start with $k$ independent lines of unit metric, one for
each packet. Packet $j$ has indicator functions $d_{jl}$ at
each index $l$, with the same dyadic coefficients $c_l$ in every packet.
Write
\[
 q_j=\sum_l d_{jl},\qquad c_l=2^{-\lambda_l},\qquad
 \lambda_l\in\mathbb Z_{>0},\qquad \sum_l c_l=1 .
\]
At each $(g,u)$ the space of order at least $a\ge1$ is spanned by the lines
with $q_j\ge a$ there. A subspace receives the intersections
with these levels and a quotient receives their images.

Use the two-line comparison of \cite[\S9.3, pp.~183--184]{AS},
\[
 (x,y)\longmapsto(x,y-x),\qquad
 (a,b)\longmapsto(\min(a,b),\max(a,b)).
\]
The two outputs have unit metrics. In independent constructions
we may select one output from each and refine their direct sum.
For clarity, the diagonal line comes first and $y-x$ is the
quotient coordinate. At level $j$ the diagonal line occurs if $\min(a,b)\ge j$
and the quotient occurs if $\max(a,b)\ge j$. With both inputs present, the lifts $(1,1),(0,1)$ have
determinant one. With just one present, its image in the quotient
is $\pm1$. These determinants multiply in successive refinements
\cite[(9.20)--(9.21) and Lemma~9.10]{AS}. To combine selected
outputs of independent comparisons, place the preceding blocks
of each construction first, then the selected outputs, then the
remaining blocks. This preserves the order within each construction.

Let $F,z_1,\ldots,z_b$ be the final scalar orders, including
any zero orders. The coordinate changes are integral and
unimodular, so the initial lines in these coordinates give
a basis $L_1,\ldots,L_k$. By \cite[Lemma~9.10]{AS} the unit
vectors of the final scalar blocks lift to a triangularization
in the sense of \cite[Definition~8.1]{AS}.
At each $(g,u)$ the multiset of positive orders is preserved, so
\[
 \sum_j R(q_j^2)=R(F^2)+\sum_h R(z_h^2).
\]
All blocks are admissible by \cite[Definition~8.3]{AS}.
Use the standard Hermitian metric in the final coordinates,
the unit flag on every scalar block and weights zero.
For a block $h$ of order $z$ the data in \cite[(8.3)]{AS}
and \cite[Lemma~6.18(a)]{AS} become
\[
 G_h=S_v=0,\qquad
 \text{local volume}=C_v(z),\qquad
 \Delta_h B_h=R(z)B(z)/e .
\]
The integrated log determinant vanishes by volume preservation
and the unit metrics. Put
\[
 \mathcal D=\sum_j\left(\sum_l W_E(d_{jl})/c_l-W_E(q_j)\right).
\]
Apply \cite[Theorem~8.4, (8.3), pp.~145--146]{AS}.
The packet terms sum to
$\mathcal D+\sum_j(A_\Gamma(q_j)+D_E R(q_j^2)/2)$.
Moving the contact sums of the $z_h$ to the right therefore gives
\begin{align}
 C_E(F)&\le B(F)R(F)/e+\tfrac12 D_E R(F^2)
 +\mathcal D+\sum_h W_E(z_h)\notag\\
 &\quad+\sum_j A_\Gamma(q_j)-\sum_h A_\Gamma(z_h)
       +(\log\Lambda)\sum_j R(q_j),\label{asscalar}
\end{align}
where $\Lambda\ge1$ bounds $\sqrt{k}\|L_j\|$ at every embedding.
Indeed the last sum in (8.3) is at most
$(\log\Lambda)\sum_j R(q_j)$ with this choice.

\section{Prescribing the intervals}\label{intervals}
We use the scalar inequality~\eqref{asscalar} to obtain
\eqref{aslimit} below. At a fixed finite cutoff the construction
involves only finitely many intervals. The upper bound for its
error will allow us to remove this cutoff before making any
change of field.

Discard intervals of height zero. Theorem~\ref{rectcomp} is immediate
for the empty list. Keep the remaining list fixed. We use $\ell$
for an auxiliary prime, $N$ for the height scale, $J$ for the number
of comparisons per interval and $X$ for the frequency cutoff.
The prime bound $K$ in Section~\ref{prelim} is fixed independently
of these parameters.

\subsection{One line for each lift}
The comparison is made over a cyclotomic extension so that we can
separate an automorphism from its complex conjugates.

Take $E_0=L(\sqrt{-1})$ and a sufficiently large odd prime $\ell$
unramified in $E_0$. Put $E=E_0(\zeta_\ell)$.
Since $\Phi_\ell(X+1)$ is Eisenstein at every prime of
$E_0$ above $\ell$, we have
\[
 s=[E:L]=[E_0:L](\ell-1),\qquad e=ms .
\]
For each $i$ and each lift $g$ of $\tau_i$ to $E$, write
\[
 I_i=[e^{t_i},e^{t_i+b_i}),\qquad
 S_{ig}(g',u)=\mathbf1_{g'=g}\mathbf1_{I_i}(u).
\]
Choose a fixed interval $[u_-,u_+)\subset(0,\infty)$,
$0<u_-<u_+<\infty$, containing the $I_i$ and partition it at
their endpoints. Take $\ell$ large enough that $(\ell-1)u_->2u_+$.
Fix integers $N,J\ge1$ and put
\[
 w_i=\lfloor N n_i\rfloor,\qquad
 Z=\min\{2^k:k\in\mathbb N,\ 2^k\ge\max(2,\max_i w_i)\}.
\]
In particular $Z=O(N)$. The general construction in
\cite[Lemma~9.11]{AS} allows two orders on each of the two
cyclotomic fibers. Here the prescribed order is supported on
one interval at one automorphism. We give a construction with
one carry and $Z$ equal shares $1/Z$.
For a function $D$ with values in $\{0,1\}$, the packet of order $aD$ with
$0\le a\le Z$ integral has $a$ marked leaves equal to $D$
and all others zero. Its contribution to $\mathcal D$ is
\[
 aZ W_E(D)-a^2 W_E(D)=a(Z-a)W_E(D).
\]

\subsection{An integer part identity}
We construct a function $D$ that agrees with $S_{ig}$ at $g$
and at every $c_\iota g$ up to a frequency tending to infinity
with $\ell$. Only these automorphisms interact with $g$ in
$A_\Gamma$. No such agreement is required at the other lifts.

Fix $(i,g)$ and write $S=S_{ig}$, $I_i=[A,B')$ and
$g(\zeta_\ell)=\zeta_\ell^h$. The two fibers over $h,-h$
are the two sides in \cite[p.~185]{AS}. On the first side
the prescribed order $w_i S$ can be positive only at $g$,
independently of frequency. On the opposite side it vanishes.

Write $\{x\}=x-\lfloor x\rfloor$. For $g'(\zeta_\ell)=\zeta_\ell^{h'}$
choose the shift
$\theta_{h'}=\{c h'/\ell\}$ with $ch\equiv-1\bmod\ell$.
Set
\[
 U+V=1/(\ell A),\quad U=1/(\ell B'),\qquad
 D(g',u)=\mathbf1_{u<X}\big(
 \lfloor (U+V)u+\theta_{h'}\rfloor
 -\lfloor Uu+\theta_{h'}\rfloor-\lfloor Vu\rfloor\big)
\]
with a common cutoff $X>\max(2,u_+)$. This is the construction in
\cite[(9.14) and proof of Corollary~9.8]{AS}.
The expression in parentheses is
$\lfloor\{Uu+\theta_{h'}\}+\{Vu\}\rfloor\in\{0,1\}$.
For $j\in\{1,\ldots,\ell-1\}$ representing $-ch'$ one has
$\theta_{h'}=1-j/\ell$. The three integer parts have first jumps
at $jA,jB',1/V$, respectively, with $1/V>\ell A$.
The first two jump again at $(j+\ell)A,(j+\ell)B'$.
Thus $D$ vanishes below $u_-$. The choices $j=1,\ell-1$ give, for $u<(\ell-1)u_-$,
\[
 D(g',u)=
 \begin{cases}
 \mathbf1_{I_i}(u)&h'=h,\\
 0&h'=-h .
 \end{cases}
\]
In particular $S\le D$. Let $d$ be the untruncated function in
parentheses in the definition of $D$. Apply \cite[Lemma~9.6, (9.14)]{AS}
with $M=\ell$, $d'=d$ and $w=S$. The slopes $U,V$ are positive,
$c$ is integral, and $S$ is a fixed step function of compact
support. It need not be constant on a cyclotomic fiber.
Thus for fixed $\ell$ as $X\to\infty$,
\[
 W_E(D)\longrightarrow0,\qquad
 \langle D,S\rangle_{W_E}\longrightarrow0
\]
where $2\langle D,S\rangle_{W_E}=W_E(D+S)-W_E(D)-W_E(S)$.
More explicitly, the bounds of \cite[Lemma~9.6, pp.~175--176]{AS}
give, for some $\eta_\ell>0$,
\[
 \frac{|W_E(D)|}{e}\ll_\ell \frac{(1+\log X)^3}{X},
 \qquad
 \frac{|\langle D,S\rangle_{W_E}|}{e}
 \ll_\ell \exp(-\eta_\ell\sqrt{\log X}).
\]
The proof in \cite[pp.~178--182]{AS} uses the explicit formula
and a classical zero-free region for Dirichlet $L$-functions.
It treats reflected pairs of zeros without assuming that they
lie on the critical line.

\subsection{Reducing a prescribed height}
For each pair $(i,g)$ we now use the same $D$ at all $J$ steps.
The aim is to leave a single line with order $w_iS$ while controlling
all the other terms in \eqref{asscalar}.

Start with the packet $ZS$. For $0\le j\le J$ put
\[
 a_j=Z-\lfloor j(Z-w_i)/J\rfloor,\qquad
 0\le\Delta_j=a_{j-1}-a_j\le1+Z/J\quad(j\ge1).
\]
Thus $a_0=Z$ and $a_J=w_i$. At step $j$ compare the current
line with a new packet $a_jD$. Keep the minimum and set the
maximum aside. Since $S\le D$ and $a_j\le a_{j-1}$,
\[
 \min(a_{j-1}S,a_jD)=a_j S,\qquad
 z_j=\max(a_{j-1}S,a_jD)=a_jD+\Delta_j S .
\]
The continuing line ends with order $w_i S$. Its initial packet
contributes zero to $\mathcal D$, and $a_j(Z-a_j)W_E(D)\to0$
at fixed $\ell,J,N$. Moreover
\[
 W_E(z_j)=a_j^2 W_E(D)+2a_j\Delta_j\langle D,S\rangle_{W_E}
               +\Delta_j^2W_E(S),
\]
so
\[
 \lim_{X\to\infty}\sum_{j=1}^J W_E(z_j)
 =W_E(S)\sum_j\Delta_j^2=O_\ell\big(J(1+N/J)^2\big).
\]

For the archimedean contribution use \cite[(5.2), (9.23)]{AS}.
For the two input orders $a,b$ write $m_*=\min(a,b)$ and
$M_*=\max(a,b)$. At any two points $x,y$, setting $r=a-b$ gives
\[
 m_*(x)m_*(y)+M_*(x)M_*(y)-a(x)a(y)-b(x)b(y)
 =\tfrac12\bigl(|r(x)r(y)|-r(x)r(y)\bigr).
\]
In particular the diagonal terms cancel. Only pairs with
$r(x)r(y)<0$ contribute to the difference. Here
\[
 a_{j-1}S-a_jD=\Delta_j S-a_j(D-S),\qquad S(D-S)=0 .
\]
For a pair with coefficient $-\kappa$ in $A_\Gamma$, the sum
on the inputs minus the sum on the outputs is
$\kappa|r(x)r(y)|$ if $r(x)r(y)<0$, and zero otherwise.
The contribution vanishes if $a_j\Delta_j=0$.
At an embedding $\iota$ only $g$ and $c_\iota g$
can interact with $g$, where $c_\iota$ is complex conjugation
at $\iota$. They lie over $h,-h$, respectively.
On either fiber a contributing point of $D-S$ at one of these
automorphisms has frequency $v\ge(\ell-1)u_->2u$ for $u\in I_i$.
With measure $du/u\,dv/v$ the two kernels satisfy
\[
 \frac1{2|u-v|}+\frac1{2(u+v)}\le\frac2v .
\]
Thus the contribution at this step is at most
\[
 2a_j\Delta_j\int_A^{B'}\frac{du}{u}
      \int_{(\ell-1)u_-}^\infty\frac{dv}{v^2}
 \ll a_j\Delta_j/\ell .
\]
The implied constant depends only on the fixed intervals.
Since
\[
 \sum_j a_j\Delta_j\le Z\sum_j\Delta_j=Z(Z-w_i)\le Z^2,
\]
the total is $O(N^2/\ell)$, independently of $J,X$ and of the
subdivision by other endpoints.

\subsection{Combining the lines and taking limits}
We combine the outputs only after the estimates for each
individual interval have been established. This keeps the diagonal
term in \eqref{rectineq} separate for each interval.

Use separate packet lines for distinct $(i,g)$. Their
prescribed outputs have disjoint supports. In successive
comparisons of these outputs retain the maximum. Every minimum
is zero and the last maximum is
\[
 F=\max_{i,g} w_i S_{ig}=\sum_{i,g} w_i S_{ig}.
\]
The $z_h$ in \eqref{asscalar} now enumerate
the blocks set aside in all these constructions, together with
any zero minima. The additional coordinate maps
have norm at most two each and preserve all positive-level volumes.
For fixed $\ell,J$ the number of lines and the coordinate norms
are bounded independently of $N,X$. Since $0\le q_j\le Z$ and
$q_j$ vanishes below $u_-$,
\[
 R(q_j)\le eZ\int_{u_-}^\infty\frac{du}{u^2}
 =\frac{eZ}{u_-}=O_{\ell,J}(N).
\]
The constants may depend on the fixed list and $E_0$.

Compute the archimedean terms in \eqref{asscalar} before
combining the prescribed lines. Telescoping gives
\[
 \sum_j A_\Gamma(q_j)-\sum_h A_\Gamma(z_h)
 = \sum_{i,g} w_i^2 A_\Gamma(S_{ig})
   +\sum_{i,g}\mathcal A_{ig},
\]
where $\mathcal A_{ig}$ is the sum of $A_\Gamma$ on the inputs
minus its sum on the outputs for $(i,g)$, including the prescribed
line among the outputs. The zero minima contribute nothing.
The sum $\sum_{i,g}w_i^2 A_\Gamma(S_{ig})$ must be retained
since $A_\Gamma(F)$ also contains cross terms.

Apply \eqref{asscalar} at finite $X$. In the terms depending on
$D$ take limits only after collecting them into $W_E$, its
polarization and the preceding archimedean difference.
There are $s$ constructions for each original interval.
Divide \eqref{asscalar} by $sN^2$ and take the limits in the
order $X\to\infty$, $N\to\infty$, $J\to\infty$ at fixed $\ell$.
After the cutoff limit the error is bounded by
\[
 O_{\ell,J}(1/N)+O_\ell\big(J(1/N+1/J)^2\big)+O(1/\ell)
\]
from the metric, the blocks set aside and the archimedean
term, respectively. Its upper limit as $N\to\infty$ is
$O_\ell(1/J)+O(1/\ell)$.
Set $q(g,u)=f_{g|_L}(\log u)$. The terms involving $F/N$
converge to those with $q$, since on this fixed partition
all their quadratic forms have finitely many coefficients.
Thus
\begin{equation}\label{aslimit}
 \frac{C_E(q)-D_E R(q^2)/2}{s}\le
 \frac{B(q)R(q)}{es}
  +\frac1s\sum_{i,g} n_i^2 A_\Gamma(S_{ig})+O(1/\ell).
\end{equation}

\section{Descent and the diagonal term}\label{descent}
We finish the proof of Theorem~\ref{rectcomp} from \eqref{aslimit}.
The unequal powers of $p$ recover the prime sum. Equal powers
supply the relative different, so only the discriminant of $L$
remains.

\subsection{The finite places}
We identify the local Galois groups with their decomposition
subgroups in $\operatorname{Gal}(E/\Q)$.

Put $q_L(\tau,u)=f_\tau(\log u)$, so that
$q(g,u)=q_L(g|_L,u)$. Write $R_L$ for the sum defining $R$
with indices in $G$. We prove the following lower bound
directly for real heights. For the contact comparison with
integral orders see \cite[Lemma~10.3]{AS}.
\begin{equation}\label{descendcontacts}
 \frac{C_E(q)-D_E R(q^2)/2}{s}
 \ge P(f)-\tfrac12D_L R_L(q_L^2).
\end{equation}
Fix $v\mid p$ of $E$, put $w=v|_L$ and write $I$ for inertia
in $\operatorname{Gal}(E_v/\Q_p)$. For $j\ge1$ the component
test gives
\[
 c(g,a-j)=c(g',a)
 \quad\Longleftrightarrow\quad
 g'g^{-1}\in\mathrm{Frob}_v^j I,
\]
where $\mathrm{Frob}_v$ is any lift of arithmetic Frobenius.
For $p>K$ the prime is unramified in $L$, even if $p=\ell$
ramifies in $E$. Hence every element of this coset restricts to
$\mathrm{Frob}_w^j$ in $L$. Each $\tau$ has $s$ lifts $g$.
For each $g$ the $|I|=e_v$ choices of $g'$ cancel the factor
$1/e_v$ in the contact. Each unordered pair occurs once in this
orientation. With $u=p^a y$ we have $p^{-a}dy/y^2=du/u^2$.
Summing over $a$ and then putting $u=e^t$ gives, for this $p,j$
at $v$, the contribution
\[
 s\log p\sum_{\tau\in G}\int_{\R}
 f_\tau(t-j\log p)f_{\mathrm{Frob}_w^j\tau}(t)e^{-t}\,dt .
\]
The weights $[E_v:\Q_p]/e$ above $w$ sum to $[L_w:\Q_p]/m$.
Averaging thus gives the class probabilities $s_p$, and summing
over $p>K,j\ge1$ gives $sP(f)$.

At every $p$ retain also the pairs of equal exponent with
$g'=\sigma g$, $1\ne\sigma\in H=I\cap\operatorname{Gal}(E_v/L_w)$.
They have the same restriction to $L$. Write $\delta_v,\delta_w$
for the different valuations over $\Q_p$ with $\nu_v(p)=\log p$.
For a uniformizer $\pi$ of $E_v$,
\[
 \sum_{1\ne\sigma\in H}\nu_v(\pi-\sigma\pi)
 =\nu_v(\mathfrak D_{E_v/L_w})=\delta_v-\delta_w .
\]
Indeed the extension over its maximal unramified intermediate
field is totally ramified with group $H$. Its integers are
generated over that field's integers by any uniformizer.
The derivative formula and transitivity of the different give
the equality \cite[Chs.~II--III]{SerreLF}, also in wild ramification.
For each $g$ take $\pi=g\pi_{g^{-1}v}$. The sum over $g,\sigma$
counts each pair twice. Its contribution at $v$ is therefore
$s(\delta_v-\delta_w)R_L(q_L^2)/2$. With the normalization $\nu_v(p)=\log p$, writing $f_v$ for
the residue degree, we have
\[
 \delta_v=\frac{\operatorname{ord}_v(\mathfrak D_{E_v/\Q_p})}{e_v}
 \log p,\qquad
 [E_v:\Q_p]\delta_v=f_v\operatorname{ord}_v(\mathfrak D_{E_v/\Q_p})\log p .
\]
The norm of the different gives
\[
 \sum_p\sum_{v\mid p}\frac{[E_v:\Q_p]}e
    (\delta_v-\delta_{v|_L})=D_E-D_L .
\]
Since the omitted contacts are nonnegative, we obtain
\[
 C_E(q)\ge sP(f)+\tfrac{s}{2}(D_E-D_L)R_L(q_L^2).
\]
Now $R(q^2)=sR_L(q_L^2)$ gives \eqref{descendcontacts}.
Finally,
\[
 B(q)=s I_0(f),\quad R(q)=s I_1(f),\quad
 R_L(q_L^2)=\sum_i(1-e^{-b_i})n_i^2 e^{-t_i},\quad
 \frac{B(q)R(q)}{es}=M(f).
\]

\subsection{The archimedean places}
The last term of \eqref{aslimit} involves the single-interval
orders $S_{ig}$. We evaluate it before letting $\ell$ tend to infinity.

\begin{proof}[Conclusion of the proof of Theorem~\ref{rectcomp}]
Fix $i$ and put $y=e^{-t_i}$, $r=e^{-b_i}$ and $d=1-r$.
The reciprocal-frequency interval for $S_{ig}$ has endpoints
$ry,y$ and length $dy$. By the subdivision identity in
\cite[\S5.1, (5.2) and p.~145]{AS}, with $G_0(x)=x\log x$,
\[
\begin{aligned}
 2A_\Gamma(S_{ig})
 &= (1-\gamma_{\rm E}-\log(2\pi\exp(1)))dy+
    G_0(y)-G_0(ry)-G_0(dy)\\
 &= y\left[-(\gamma_{\rm E}+\log(2\pi))d-r\log r-d\log d\right].
\end{aligned}
\]
There is no conjugate pair since $c_\iota g\ne g$ at every embedding $\iota$.
Since $-r\log r=d b_i/(e^{b_i}-1)$ and each $\tau_i$ has $s$ lifts,
\[
 \frac{1}{s}\sum_{g|_L=\tau_i} A_\Gamma(S_{ig})
 +\tfrac12 D_L dy=e^{-t_i} C_L(b_i).
\]
Combine \eqref{aslimit} and \eqref{descendcontacts} and let
$\ell\to\infty$ to obtain \eqref{rectineq}. The error tends to zero since its
implied constant depends only on the original list and $E_0$.
\end{proof}

\bigskip
\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA\\[2pt]
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{minipage}
\end{document}